\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,margin=1.1in]{geometry}
\usepackage{amssymb,mathtools}
\usepackage[expansion=false]{microtype}
\usepackage[hidelinks,pdfauthor={Sihan Chen},
  pdftitle={Long shadows, extremal shells of integral lattices, and stable intersection forms of smooth fillings}]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}

\title[Long shadows and extremal shells]{Long shadows, extremal shells of integral lattices, and stable intersection forms of smooth fillings}
\author{Sihan Chen}
\date{December 2026}
\subjclass[2020]{Primary 11H06, 57K40; Secondary 11F27, 52C17, 94B05}
\keywords{Elkies's long-shadow question, Choe--Park conjecture, characteristic covector, lattice shell, definite filling, self-dual code}

\begin{document}
\begin{abstract}
We answer Elkies's long-shadow question for positive definite integral
unimodular lattices. For each fixed integer \(k\ge0\), if every characteristic
vector of a rank-\(n\) lattice has squared norm at least \(n-8k\), the
orthogonal complement of its unit vectors has bounded rank. We give
an explicit bound and extend rank boundedness to arbitrary determinant,
answering Behrens and Golla's lattice question in this generality.
As an application we resolve Fr\o yshov's finiteness question for odd
reduced intersection forms and the Choe--Park conjecture for negative
definite fillings of rational homology three-spheres. More generally,
the intersection forms of smooth negative semidefinite fillings of
any fixed closed oriented three-manifold have finitely many stable
isometry classes, up to adjoining diagonal \(-1\) summands.

For every fixed \(j\) we determine the exact maximum number of vectors
of squared norm \(j\) in an integral lattice of sufficiently large rank,
together with the equality cases. We characterize all joint limits of
normalized shell counts by return masses of symmetric random walks on
countable abelian groups and realize these limits by unimodular lattices.
A consequence is fixed-deficit finiteness in the standard rational
isometry classes at ten strongly modular levels, including finiteness
at fixed odd minimum for \(s\)-extremal lattices in the setting of
Nebe and Schindelar. For Elkies's binary self-dual code problem we
prove a reduced-length bound of optimal linear order in the shadow deficit.
\end{abstract}
\maketitle

\noindent\textit{Notice on overlap.}
Time constraints limited the scope and depth of the literature search.
If you find substantial overlap with your own work already made public,
please contact the author at
\href{mailto:3565586261@qq.com}{\nolinkurl{3565586261@qq.com}}.

\section{Introduction}

\subsection{The long-shadow problem}
Let \(L\) be a positive definite integral lattice of rank \(n\). We
write \(L^*\) for its dual in \(L\otimes_{\mathbb Z}\mathbb R\).
The characteristic covectors are
\[
 \operatorname{Char}(L)
 =\{w\in L^*:(w,x)\equiv(x,x)\pmod{2}\text{ for every }x\in L\}.
\]
They form a nonempty coset of \(2L^*\), since the homomorphism
\(x\mapsto (x,x)\pmod{2}\) lifts to an integral linear functional on \(L\).
We set
\[
 s(L)=\min_{w\in\operatorname{Char}(L)}\|w\|^2,\qquad
 d(L)=n-s(L).
\]
Both \(s\) and \(d\) are additive under orthogonal sums. Every unit
vector splits off an orthogonal copy of \(\mathbb Z\) by integral
projection, and distinct unit axes are mutually orthogonal. Their
orthogonal complement \(L_{\mathrm{red}}\) is intrinsic. In particular,
\(d(L_{\mathrm{red}})=d(L)\) because \(s(\mathbb Z)=1\).

Elkies proved that \(s(L)\le n\) for unimodular \(L\), with equality
precisely for \(\mathbb Z^n\) \cite{ElkiesStandard}. He then asked
whether an upper bound on \(d(L)\) bounds the rank of \(L_{\mathrm{red}}\).
He proved this for \(d(L)\le 8\), with optimal bound \(23\)
\cite[p.~650]{ElkiesLong}. Gaulter settled the cases \(d(L)\le 16\)
and \(d(L)\le 24\) \cite[Theorems~4.3 and~4.5]{GaulterFirst}.
The bound for \(d(L)=16\) was subsequently reduced to \(89\), with a
sharp bound of \(46\) in the absence of roots
\cite{GaulterTwo,NebeVenkov}. Harada constructed examples of defect \(16\) and minimum \(3\),
and of defect \(24\) and minimum \(4\) \cite{HaradaLong}.
Ernvall-Hyt\"onen obtained bounds for a more restricted family
conditional on the Belfiore--Sol\'e conjecture
\cite[Theorem~9]{ErnvallHytonen}. Bennett and Fridberg state the
all-defect finiteness assertion as their Hypothesis~2.8
\cite{BennettFridbergCodes}.

\begin{theorem}[Elkies's long-shadow question]\label{thm:elkies}
For every integer \(k\ge 0\) there is an integer \(B(k)\) such that
every positive definite integral unimodular lattice \(L\) of rank \(n\)
with \(s(L)\ge n-8k\) satisfies
\[
 L\cong \mathbb Z^r\perp L_{\mathrm{red}},
 \qquad \operatorname{rk}(L_{\mathrm{red}})\le B(k).
\]
There are only finitely many possible reduced lattices up to isometry.
One may take \(B(0)=0\) and, for \(k\ge1\),
\begin{equation}\label{eq:rank-bound}
 B(k)=\left\lceil\frac{k}{2}\exp\!\left(3^{k-1}k
        \bigl(2\log(16k)+\log(65538)\bigr)\right)\right\rceil .
\end{equation}
\end{theorem}

The bound in \eqref{eq:rank-bound} is uniform in the rank.
Orthogonal sums of the shorter Leech lattice show that the optimal
bound is at least \(23k\) \cite{ElkiesLong}.

The proof uses the theta series of \(L\) and its shadow as two expansions
of the same polynomial. Gaulter's midpoint argument implies that distinct
shortest vectors of \(\tfrac12\operatorname{Char}(L)\) are distinct modulo \(2L\)
\cite[Lemma~3.2]{GaulterFirst}. We apply a Gaussian second-moment identity,
a specialization of a theta relation of Regev and Stephens-Davidowitz
\cite[Eq.~(2)]{RegevGaussians}, to the entire shadow. Normalizing by
the identity for \(\mathbb Z\) gives an inequality for evaluations of
the theta polynomial at the two cusps, with no rank-dependent factor.
A compactness argument then gives boundedness, and control of the
roots of the same polynomial gives the explicit bound
\eqref{eq:rank-bound}.

\subsection{Definite and semidefinite fillings}
Theorem~\ref{thm:all-integral-defect} extends the reduced-rank bound
to positive definite integral lattices of arbitrary determinant.
It uses the embedding of four copies of an integral lattice into a
unimodular lattice due to Owens and Strle \cite[Proposition~3.1]{OwensStrle}.
Averaging over the characters of the finite quotient controls
characteristic covectors on the original lattice. The resulting rank
bound depends only on \(d(L)\).

Fr\o yshov asked whether the possible reduced intersection forms
of smooth negative definite four-manifolds with a fixed rational
homology sphere boundary are finite in the odd case
\cite[p.~374]{Froyshov}. Choe and Park conjectured stable finiteness
for every fixed rational homology three-sphere and established it
under additional hypotheses \cite{ChoePark}. There are also
classifications for particular boundaries and families of surgeries
\cite{ScadutoFloer,GollaScaduto}. Behrens and Golla bounded the defect
for general negative semidefinite fillings by a correction term of the
boundary. They deduced finiteness for even reduced forms and asked
for a rank bound in general \cite[Question~5.5]{BehrensGolla}.
Theorem~\ref{thm:fillings} gives the desired finiteness, including the
radical of the full intersection form when the boundary has positive
first Betti number. The corresponding statement for simply connected
fillings up to stable oriented homeomorphism follows from Boyer's
classification for a fixed form \cite{Boyer}.

\subsection{Short shells and related finiteness theorems}
Let \(A_j(L)=\#\{x\in L:\|x\|^2=j\}\). For every fixed \(J\) the
numbers \(j!A_j(L)/n^j\), \(1\le j\le J\), are within \(O_J(n^{-1})\)
of the first \(J\) moments of a single random variable on \([-2,2]\)
(Theorem~\ref{thm:shell-finite}). The large \(A\) and \(D\) components
of the root system supply the leading contributions. Integrality
imposes relations among their coordinates, and character
orthogonality expresses those restrictions as moments.

Theorem~\ref{thm:all-shell-limits} gives a converse. The limits of
\(j!A_j(L)/n^j\) are exactly the sequences \(2^j\mu^{*j}(0)\), where
\(\mu\) is a symmetric subprobability measure on a countable abelian
group. Every such sequence occurs for odd unimodular lattices, and
the sequences with vanishing odd terms also occur for even unimodular
lattices. This description yields the limiting shell profiles at the
cubic extremum among lattices with no unit vector. We then determine
that extremum exactly for sufficiently large \(n\), including its
equality cases (Theorem~\ref{thm:unitfree-cubic}). We also obtain the
sharp asymptotic constant for the norm-three kissing number when the
minimum is at least three.

For arbitrary integral lattices and each fixed \(j\ge1\),
Theorem~\ref{thm:exact-shell} gives the exact bound
\(A_j(L)\le A_j(\mathbb Z^n)\) for all sufficiently large \(n\).
Equality for odd \(j\) characterizes \(\mathbb Z^n\). For even \(j\)
it also occurs for \(D_n\) and, when \(4\mid n\), its integral
half-spin extension \(D_n^+\). The fixed-\(j\) estimates of Regev and
Stephens-Davidowitz \cite{IntegralReverse} give the order of growth,
and Kominers \cite{KominersShell} classified equality in their
general spherical-code bound. The full Gaussian-mass comparison
at every scale is a separate question \cite{RSAnnals,KominersGaussian}.

The same moment estimate bounds the rank of a lattice with no unit
vector when its theta series has bounded polynomial degree.
Theorem~\ref{thm:strong-levels} uses this to prove fixed-deficit
finiteness for strongly modular lattices in the rational isometry
classes considered by Rains and Sloane, Nebe, and Nebe and Schindelar
\cite{RainsSloane,NebeStrong,NebeSchindelar}. It includes the fixed
odd-minimum assertion for \(s\)-extremal lattices. In the binary
self-dual setting, a separate argument gives a bound of optimal
linear order for the reduced length
(Theorem~\ref{thm:binary-linear}), strengthening the finiteness
assertion in Elkies's second question.

\setcounter{tocdepth}{1}
\tableofcontents

\section{The long-shadow bound}\label{sec:unimodular}

\subsection{A Gaussian identity for a lattice translate}
For \(t>0\) set \(q=e^{-\pi t}\) and write
\[
 \Theta_X(t)=\sum_{x\in X}e^{-\pi t\|x\|^2}
\]
when \(X\) is a lattice or a translate. We use
\[
 \vartheta_3(it)=\sum_{a\in\mathbb Z}q^{a^2},\qquad
 \vartheta_4(it)=\sum_{a\in\mathbb Z}(-1)^a q^{a^2},\qquad
 \vartheta_2(it)=\sum_{a\in\mathbb Z}q^{(a+1/2)^2}.
\]

\begin{lemma}\label{lem:mid}
Let \(H\) be a Euclidean lattice of rank \(n\), and let \(T\) be a
translate of \(H\). For a class \(D\) of \(T\) modulo \(2H\), put
\(M_D(t)=\sum_{x\in D}e^{-\pi t\|x\|^2}\). Then
\begin{equation}\label{eq:midpoint-identity}
 \sum_D M_D(t)^2=\Theta_T(2t)\Theta_H(2t),\qquad
 \Theta_T(t)^2\le 2^n\Theta_T(2t)\Theta_H(2t).
\end{equation}
\end{lemma}

\begin{proof}
The identity is the specialization \(y=0\) of the Gaussian
coset formula in \cite[Eq.~(2)]{RegevGaussians}, with the scale chosen
as in \eqref{eq:midpoint-identity}. For completeness, if \(x,y\in T\)
are congruent modulo \(2H\), then
\[
 a=(x+y)/2\in T,\qquad b=(x-y)/2\in H.
\]
Conversely, \(a\in T\) and \(b\in H\) give the ordered pair
\((a+b,a-b)\) in a common coset. The squared lengths of the pair sum
to \(2\|a\|^2+2\|b\|^2\). Summing the corresponding weights proves the
identity. Cauchy--Schwarz for the \(2^n\) class masses proves the
inequality.
\end{proof}

\subsection{The theta polynomial at the two cusps}
For unimodular \(L\), fix \(w\in\operatorname{Char}(L)\) and let
\(S=\tfrac12w+L\) be its shadow. Then \(s(L)=4\min_{x\in S}\|x\|^2\).
Using theta constants at \(it\), put
\[
 u(t)=\frac{\vartheta_2^4\vartheta_4^4}{16\vartheta_3^8},
 \qquad
 v(t)=-\frac{\vartheta_3^4\vartheta_4^4}{16\vartheta_2^8}.
\]

\begin{lemma}\label{lem:poly}
There is a real polynomial \(P\) such that
\[
 \Theta_L(t)=\vartheta_3(it)^n P(u(t)),\qquad
 \Theta_S(t)=\vartheta_2(it)^n P(v(t)).
\]
It satisfies \(P(0)=1\) and \(\deg P=d(L)/8\).
If \(L\) has no unit vector, then \(P'(0)=-2n\).
\end{lemma}

\begin{proof}
The Hecke expansion and its shadow transformation
\cite[Eqs.~(3)--(7)]{ElkiesLong} write \(\Theta_L,\Theta_S\) as the
same weighted homogeneous polynomial in
\((\vartheta_3,E_4)\) and \((\vartheta_2,E_4)\), respectively, with
degrees \(1,8\) and total degree \(n\). Here \(E_4=\Theta_{E_8}\)
in the theta-series convention above. The Jacobi identities give
\[
 \frac{E_4(it)}{\vartheta_3(it)^8}=1-16u(t),\qquad
 \frac{E_4(it)}{\vartheta_2(it)^8}=1-16v(t).
\]
Thus both quotients by the corresponding \(n\)th power are values of
a single polynomial \(P\). As \(t\to\infty\),
\[
 \vartheta_3(it)=1+2q+O(q^4),\qquad
 \vartheta_2(it)=2q^{1/4}(1+O(q^2)),\qquad
 u(t)=q+O(q^2),\qquad
 v(t)\sim-\frac1{4096q^2}.
\]
The constant term of \(\Theta_L\) gives \(P(0)=1\). In the shadow
expansion a term \(v(t)^a\) contributes first at exponent \(n/4-2a\),
and these exponents are distinct. The first exponent of \(\Theta_S\)
is \(s(L)/4\), so \(n/4-2\deg P=s(L)/4\). Finally the coefficient
of \(q\) in \(\Theta_L\) is \(2n+P'(0)\), which vanishes when \(L\)
has no unit vector.
\end{proof}

\subsection{Proof of boundedness}
For the translate \(\mathbb Z+\tfrac12\), negation interchanges its
two cosets modulo \(2\mathbb Z\). These have equal Gaussian mass, so
the inequality in \eqref{eq:midpoint-identity} is an equality.
In theta notation this gives the duplication formula
\[
 \vartheta_2(it)^2=2\,\vartheta_2(2it)\vartheta_3(2it).
\]
Apply \eqref{eq:midpoint-identity} to \(H=L\) and \(T=S\). Using
Lemma~\ref{lem:poly} and dividing out the \(n\)th power of the preceding
identity gives
\begin{equation}\label{eq:two-cusps}
 P(v(t))^2\le P(v(2t))P(u(2t))\qquad(t>0).
\end{equation}

\begin{proof}[Proof of Theorem~\ref{thm:elkies}]
We may take \(L\) reduced, since its defect is unchanged by the
unit summands. If the reduced ranks were unbounded at fixed \(k\),
the polynomials of Lemma~\ref{lem:poly} would have degree at most
\(k\), constant term \(1\), and unbounded first coefficient in
absolute value. Divide each polynomial by the largest absolute
value of its coefficients. By passing to a subsequence we obtain
a coefficientwise limit \(Q\) of degree at most \(k\) whose largest
absolute coefficient is \(1\) and for which \(Q(0)=0\).
Because \eqref{eq:two-cusps} is homogeneous, the limit \(Q\)
satisfies it for every fixed \(t>0\).

Let \(a=\deg Q\ge1\) and let \(c\ne 0\) be its leading coefficient.
Divide \eqref{eq:two-cusps} for \(Q\) by \(|v(t)|^{2a}\).
The left side tends to \(c^2\) as \(t\to\infty\). On the right,
\(Q(v(2t))/|v(t)|^{2a}\) stays bounded, since
\(|v(2t)|/|v(t)|^2\to4096\). The other factor tends to \(Q(0)=0\).
This contradiction bounds the reduced rank. Finiteness of the
isometry classes follows from finiteness of positive definite
integral lattices of bounded rank and determinant
\cite[Chap.~II, p.~18]{MilnorHusemoller}. The explicit choice
\eqref{eq:rank-bound} is proved in Appendix~\ref{app:effective}.
\end{proof}

\section{Integral lattices of arbitrary determinant}\label{sec:arbitrary}

The determinant bound in the finiteness assertion can be separated
from the reduced-rank bound. The latter uses the unimodular theorem
together with the following estimate.

\begin{lemma}\label{lem:character-average}
Let \(U=\mathbb Z^r\perp V\) be a positive definite integral
unimodular lattice, and let \(M\subset U\) have finite index.
If \(M\) contains no unit vector, then
\[
 s(M)\le \frac r2+4\rho(V)^2,
\]
where \(\rho(V)\) is the Euclidean covering radius, with \(\rho(0)=0\).
\end{lemma}

\begin{proof}
Put \(A=U/M\). The pairing modulo \(\mathbb Z\) is a map from
\(M^*\) to \(\operatorname{Hom}(A,\mathbb Q/\mathbb Z)\) with
kernel \(U^*=U\). It induces an isomorphism on \(M^*/U\), since
both finite groups have order \([U:M]\). For a uniformly chosen character of \(A\), take
a representative \(y\in M^*\) of the corresponding coset. If \(w\)
is characteristic on \(U\), then every vector in
\[
 w+2y+2U
\]
is characteristic on \(M\).

For a standard unit vector \(e_i\) in \(\mathbb Z^r\), write \(c_i\)
for its class in \(A\). Its order \(t_i\) is at least two, since
otherwise \(e_i\in M\). Every character of \(\langle c_i\rangle\)
extends to \(A\), so \((y,e_i)\bmod\mathbb Z\) is uniform on
\(\tfrac1{t_i}\mathbb Z/\mathbb Z\). Also \((w,e_i)\) is odd.
Consequently the \(i\)th coordinate of \(w+2y\), reduced modulo
\(2\mathbb Z\) to a representative of least absolute value, has
expected square
\[
 \frac{1}{t_i}\sum_{j=0}^{t_i-1}
      \left(1-\frac{2j}{t_i}\right)^2
 =\frac13+\frac{2}{3t_i^2}\le\frac12 .
\]
The representatives can be chosen in each coordinate simultaneously
because \(2U=(2\mathbb Z)^r\perp 2V\). In the \(V\)-component, a
shortest representative has length at most \(2\rho(V)\).
For each character use these representatives to select a
characteristic covector of \(M\). Linearity of expectation bounds
the average squared norm by \(r/2+4\rho(V)^2\), which bounds the
minimum \(s(M)\).
\end{proof}

\begin{theorem}\label{thm:all-integral-defect}
Let \(D\ge0\), and let \(L\) be a positive definite integral lattice
with \(d(L)\le D\). With \(B=B(\lfloor D/2\rfloor)\) as in
Theorem~\ref{thm:elkies},
\[
 \operatorname{rk}(L_{\mathrm{red}})
 \le 2D+\frac{B(B-1)}4 .
\]
For any fixed upper bound on \(\det L\), the reduced lattices comprise
only finitely many isometry classes. Here \(\det L\) denotes the
Gram determinant.
\end{theorem}

\begin{proof}
Replace \(L\) by its reduced summand and let \(n\) be its rank.
The lattice \(M=L^{\perp 4}\) embeds with finite index into a positive
definite integral unimodular lattice \(U\) of rank \(4n\), by Owens
and Strle \cite[Proposition~3.1]{OwensStrle}. A characteristic vector
of \(U\) is a characteristic covector of \(M\) in the same Euclidean
space. Thus \(s(U)\ge s(M)=4s(L)\), giving \(d(U)\le4D\).
By Lemma~\ref{lem:poly}, \(d(U)\) is a nonnegative multiple of eight.
Write \(U=\mathbb Z^r\perp V\) with \(V\) reduced, and put
\(b=\operatorname{rk}(V)\). Theorem~\ref{thm:elkies} gives
\(b\le B\) and \(r=4n-b\).

Since \(L\) is reduced, \(M\) contains no unit vector.
Lemma~\ref{lem:character-average} now gives
\[
 4(n-D)\le s(M)\le (4n-b)/2+4\rho(V)^2.
\]
For \(b>0\), Banaszczyk's transference bound
\(\rho(V)\lambda_1(V^*)\le b/2\) \cite{Banaszczyk} applies, where
\(\lambda_1\) denotes the length of a shortest nonzero vector.
The reduced lattice \(V\) is unimodular and has
\(\lambda_1(V)=\lambda_1(V^*)\ge\sqrt{2}\). Hence
\(4\rho(V)^2\le b^2/2\), also true when \(b=0\).
Substitution gives \(n\le2D+b(b-1)/4\). The bound with \(B\) follows
because \(b(b-1)\) is nondecreasing on the nonnegative integers.
The Gram determinant is preserved on removing the unit summands,
and the finiteness assertion follows from bounded rank and determinant.
\end{proof}

\section{Stable intersection forms of smooth fillings}\label{sec:fillings}

Let \(Y\) be a closed connected oriented three-manifold. All fillings
in this section are smooth, compact and oriented, with boundary
orientation \(Y\). For a filling \(Z\), denote its intersection form
on \(\Lambda_Z=H_2(Z;\mathbb Z)/\operatorname{Tor}\) by \(Q_Z\).
Its radical \(R_Z\) is primitive, since it is the kernel of the map
\(\Lambda_Z\to\operatorname{Hom}(\Lambda_Z,\mathbb Z)\) defined by
the pairing. Let \(S_Z\) be the nondegenerate form on
\(\Lambda_Z/R_Z\). An integral splitting of this free quotient
expresses \(Q_Z\) as the orthogonal sum of \(S_Z\) and a zero form.

\begin{lemma}\label{lem:boundary-determinant}
For a filling \(Z\) of \(Y\),
\[
 \operatorname{rk}(R_Z)\le b_1(Y),\qquad
 |\det S_Z|\le |\operatorname{Tor}H_1(Y;\mathbb Z)|.
\]
The determinant in rank zero is \(1\).
\end{lemma}

\begin{proof}
Let \(j:H_2(Z;\mathbb Z)\to H_2(Z,Y;\mathbb Z)\) be the natural
map. Poincar\'e--Lefschetz duality and the universal coefficient
theorem identify the induced map on the free parts with
\(Q_Z:\Lambda_Z\to\Lambda_Z^\vee\), where
\(\Lambda_Z^\vee=\operatorname{Hom}(\Lambda_Z,\mathbb Z)\).
Over \(\mathbb Q\), exactness identifies the radical with the image
of \(H_2(Y;\mathbb Q)\), of dimension at most \(b_1(Y)\).

For the determinant bound, the homology sequence embeds
\(C=\operatorname{coker}j\) into \(H_1(Y;\mathbb Z)\).
Passing to free parts before forming the cokernel amounts to
quotienting \(C\) by the image of
\(\operatorname{Tor}H_2(Z,Y;\mathbb Z)\). This image is finite.
For any finite subgroup \(F\subset C\), the map
\(\operatorname{Tor}C\to\operatorname{Tor}(C/F)\) is surjective,
since an element whose multiple lies in \(F\) already has finite
order. Thus the torsion subgroup of \(\operatorname{coker}Q_Z\)
has order at most \(|\operatorname{Tor}H_1(Y;\mathbb Z)|\).
In the integral splitting along \(R_Z\), this torsion subgroup
is the discriminant group of \(S_Z\), of order \(|\det S_Z|\).
This is the determinant estimate used in
\cite[Sec.~5]{BehrensGolla}.
\end{proof}

Write \(\underline d(Y,\mathfrak t)\) for the fully twisted
Heegaard Floer correction term over \(\mathbb F_2\) of Behrens and
Golla. Define
\[
 D_Y=\max_{\substack{\mathfrak t\in\operatorname{Spin}^c(Y)\\
                         c_1(\mathfrak t)\ {\rm torsion}}}
          \bigl(4\underline d(Y,\mathfrak t)+2b_1(Y)\bigr).
\]
The indexing set is finite and nonempty. Stabilization for negative
semidefinite forms means adjoining orthogonal copies of
\(\langle-1\rangle\), with the same convention for the nondegenerate
quotient and the full form.

\begin{theorem}\label{thm:fillings}
For any fixed \(Y\), the nondegenerate intersection forms \(S_Z\) of
its negative semidefinite fillings form only finitely many stable
isometry classes. The same is true of the full forms \(Q_Z\).
If such a filling exists, then \(D_Y\ge0\). In that case the
orthogonal complement in \(S_Z\) of the vectors of square \(-1\)
has rank at most
\[
 2D_Y+\frac{B_Y(B_Y-1)}4,\qquad
 B_Y=B(\lfloor D_Y/2\rfloor).
\]
The corresponding statements for positive semidefinite fillings use
\(D_{-Y}\) and stabilization by \(\langle +1\rangle\).
\end{theorem}

\begin{proof}
If \(Z\) is negative semidefinite, then \(L=-S_Z\) is positive
definite of rank \(b_2^-(Z)\).
Behrens and Golla \cite[Theorem~5.2]{BehrensGolla} give
\(b_2^-(Z)+\kappa^2\le D_Y\) for every characteristic covector
\(\kappa\) of \(S_Z\), with \(\kappa^2\) computed in the negative form.
Maximizing the left side gives \(d(L)\le D_Y\).
Nonnegativity of \(D_Y\) is \cite[Corollary~5.3]{BehrensGolla}.
Together with Lemma~\ref{lem:boundary-determinant},
Theorem~\ref{thm:all-integral-defect} gives the rank bound and
finiteness of the reduced forms of \(L\). Since \(R_Z\) is a zero
summand of rank at most \(b_1(Y)\), the full forms are also finite
up to stabilization. Reverse orientations to obtain the positive case.
\end{proof}

For a fixed nonempty disjoint union \(Y_1\sqcup\cdots\sqcup Y_h\),
attach boundary one-handles along a tree connecting the boundary
components. The boundary becomes \(Y_1\#\cdots\#Y_h\).
The relative handle complex is concentrated in degree one, so this
operation preserves integral second homology. Classes can be
represented in the original interior, which preserves the pairing.
If the filling also has closed components, combine each with the
component with boundary by an interior connected sum, preserving the
orthogonal sum of the intersection forms. Thus the stability assertion
holds for any fixed nonempty boundary, including Fr\o yshov's disjoint
unions of rational homology spheres.

For a connected rational homology sphere \(R_Z=0\), and the
theorem proves the Choe--Park conjecture \cite[Introduction]{ChoePark}.
For general \(Y\) it extends \cite[Corollary~5.4]{BehrensGolla}
to odd reduced forms. The lattice estimate in
Theorem~\ref{thm:all-integral-defect} answers
\cite[Question~5.5]{BehrensGolla} for arbitrary determinant.

\begin{corollary}\label{cor:boyer}
For each closed connected oriented three-manifold \(Y\), its simply
connected negative semidefinite fillings form finitely many oriented
homeomorphism types up to interior connected sum with
\(\overline{\mathbb{CP}}^{\,2}\). For positive semidefinite fillings
use \(\mathbb{CP}^2\).
\end{corollary}

\begin{proof}
Let \(a\) be the order of the group of automorphisms of the torsion
linking pairing on \(H_1(Y;\mathbb Z)\). For any fixed odd
intersection form, Boyer's classification
\cite[Theorem~(0.1)]{Boyer} associates to a simply connected filling
a double coset of subgroups of this group and the Kirby--Siebenmann
invariant. These invariants distinguish the oriented homeomorphism
types. The Kirby--Siebenmann invariant vanishes for smooth fillings,
so for a fixed odd form there are at most \(a\) such types.

There are finitely many stable intersection forms by
Theorem~\ref{thm:fillings}. If more than \(a\) stable homeomorphism
types realized one of them, choose \(a+1\) representatives. Blow up
each to a common rank strictly above all of their ranks.
Their forms then agree, since the reduced form and the radical
agree and the rank determines the number of \(\langle-1\rangle\)
summands. The blowups preserve simple connectivity and make the
common form odd. The bound for a fixed odd form now identifies
two of these stabilized fillings by an oriented homeomorphism.
This contradicts the choice of the representatives. The positive
assertion follows by reversing orientations.
\end{proof}

\section{Finite moment estimates for integral lattice shells}
\label{sec:shell-limit}

The estimate below applies to arbitrary positive definite integral
lattices. Its error term is uniform in the lattice for a fixed
number of shells.

\begin{theorem}\label{thm:shell-finite}
For every integer $J\ge1$ there is a constant $C_J$ with the following
property. For every positive definite integral lattice $L$ of rank
$n\ge1$ there is a real random variable $X=X(L,J)$ supported on
$[-2,2]$ such that
\[
 \left|\frac{j! A_j(L)}{n^j}-\mathbb E X^j\right|
 \le \frac{C_J}{n}\qquad(1\le j\le J).
\]
\end{theorem}

\begin{proof}
\emph{Coordinates on the large root components.}
Enlarge $J$ to at least two and fix $R=128(J+1)^2$. The vectors of
squared norm two form a simply laced root system in their span,
since reflection in a root $\alpha$ sends $x$ to $x-(x,\alpha)\alpha$
and preserves $L$. Select the irreducible components of rank at least
$R$. These have type $A_r$ or $D_r$ by the classification of simply
laced root systems \cite[Chap.~4]{ConwaySloane}. Write $V_0$ for the
orthogonal complement of the selected components. For $u\in V_0$ we have
\begin{equation}\label{eq:residual-root-bound}
 \sum_{\alpha\in V_0,\ \alpha\text{ a root}}(u,\alpha)^2
 \le 8R\|u\|^2 .
\end{equation}
Indeed, on an irreducible component $\Phi$ of rank $t<R$ the
self-adjoint operator $\sum_{\alpha\in\Phi}\alpha\otimes\alpha$
commutes with the Weyl group and is scalar on its irreducible span.
Taking its trace gives the scalar $2|\Phi|/t$, at most $8t$ by the
root counts for types $A,D,E$. The component spans are orthogonal.

Fix $1\le j\le J$ and $x\in L$ of squared norm $j$. Its projection
to each selected component lies in the dual of its root lattice.
For $D_r$ the coordinates are all integral or all half-integral, and
the latter requires squared norm at least $r/4>J$. For $A_r$ write
the projection as $z-\bar z\mathbf1$, with $z\in\mathbb Z^{r+1}$,
and normalize $\bar z=(\sum z_i)/(r+1)$ to lie in $[-1/2,1/2)$.
This chooses a unique integral representative, since two representatives
differ by an integral multiple of $\mathbf1$. Use $z$ collectively
for these integer arrays, writing $Pz$ for the projection to the
selected root spans, with the identity projection in type $D$.
In type $A$, $|z_i|\le2|z_i-\bar z|$ for every coordinate. Consequently
\[
 \sum |z_i|\le \sum z_i^2\le4J,\qquad
 \|Pz\|^2=l-\epsilon,\quad l=\sum z_i^2,\quad
 \epsilon=\sum_{b\ \mathrm{of\ type}\ A}
       \frac{(\sum_i z_{b,i})^2}{r_b+1}\le\frac{16J^2}{R}<\frac18 .
\]
All sums other than the indicated type-$A$ sum run over all selected
coordinates. The inequality $\|Pz\|^2\le j$ and $\epsilon<1/8$ imply
$l\le j$, by integrality of $l$. Thus $u=x-Pz\in V_0$ has squared
norm $b_0=h+\epsilon$, where $h=j-l\ge0$.

\medskip
\noindent\emph{Counting vectors with $h\ge1$.}
Fix the array $z$. For two distinct residual vectors $u,u'$, the
integer $t=j-(Pz+u,Pz+u')$ is positive and
$(u,u')=b_0-t$. Join the two residuals if $t=1$.
Their difference $\alpha=u-u'$ is then a root in $V_0$ with
$(u,\alpha)=1$. At a fixed $u$ these roots are distinct, so
\eqref{eq:residual-root-bound} bounds the maximum degree by $8RJ$.
Color the graph with at most $1+8RJ$ colors. In a color class
$t\ge2$, and the nonnegative inner products between unit
normalizations of the residuals occur only for $2\le t\le h$.
There are at most $h-1$ such values, and every negative inner
product is at most $-1/(2J)$ since $b_0\le J$ and
$\epsilon<1/8$. For $h\ge2$, the uniform part of the spherical code
bound \cite[Theorem~1.4]{SphericalAngles} gives $O_J(n^{h-1})$
vectors in each class. For $h=1$, nonnegativity of the squared
norm of the sum of the unit vectors gives the bound $1+2J$.
The total number of slots is at most $2n$, and an integer array of
squared norm $l$ occupies at most $l$ slots. There are therefore
$O_J(n^l)$ such arrays. All cases with $h\ge1$ together contribute
$O_J(n^{j-1})$ vectors to $A_j(L)$.

\medskip
\noindent\emph{Relations among the blocks when $h=0$.}
The residual has squared norm $\epsilon<1/8$, so two candidate
residuals differ by a lattice vector of length at most
$2\sqrt{\epsilon}<1$. Thus at most one completion exists for each
array. Arrays with an entry of absolute value at least two occupy
at most $j-1$ slots and contribute $O_J(n^{j-1})$.
It remains to count arrays with $j$ entries equal to $\pm1$
in distinct slots. Every such array obeys the chosen normalization
in the $A$ blocks, since its coordinate sum in each block has
absolute value at most $J$.

Let $G$ be the direct sum of one copy of $\mathbb Z$ for each selected
$A$ component and one copy of $\mathbb Z/2$ for each selected $D$
component. Write $e_b$ for the generator in block $b$. The signature
$s\in G$ of an array records its coordinate sum in each block. Define
\[
 B(s,t)=\sum_{b\ \mathrm{of\ type}\ A}\frac{s_bt_b}{r_b+1}.
\]
Call $s$ admissible if there exists $u_s\in V_0$ with
$Pz+u_s\in L$ and $\|u_s\|^2=B(s,s)$ for some integer array of
signature $s$. Any two such arrays have projected difference in the
sum of the selected root lattices, so the choice of array is immaterial.
Generate a subgroup $H\subset G$ by the admissible signatures expressible
as at most $J$ signed generators. Every element of $H$ is admissible.
In fact, choose one witness for each generating signature. For two of
these witnesses, the inner product of their selected projections is
$(z,z')-B(s,t)$. Thus integrality of the full inner product gives
\[
 (u_s,u_t)-B(s,t)\in\mathbb Z .
\]
Both terms in this difference have absolute value at most $J^2/R$.
Indeed, $B(s,s)\le J^2/R$ for a generating signature, and the
inequalities follow by Cauchy--Schwarz.
The difference is zero. Thus every integral linear combination of the
witnesses has residual squared norm given exactly by $B$ on its combined
signature. Its full vector belongs to $L$, proving the assertion.
For a signed $j$-slot array with signature $s$, the projected norm
is $j-B(s,s)$. It can be completed to a vector in the shell
precisely if $s\in H$, since its signature has length at most $J$.

An important consequence of admissibility is
\begin{equation}\label{eq:distinct-block-marks}
 e_b\ne\pm e_c\ \text{in }G/H\qquad(b\ne c).
\end{equation}
If $e_b\pm e_c\in H$, take an array with one signed entry in each
of the two blocks. Its admissible completion would be a root with
nonzero projection to two distinct root components. Every root
belongs to just one component, giving the contradiction.

\medskip
\noindent\emph{Character averaging.}
Delete one slot from each $A_r$ block to leave exactly $r_b$ slots in
every block. For an ordered admissible tuple with a deleted slot,
mark such a position and fix the other $j-1$ signed slots, with
signature $s$. By \eqref{eq:distinct-block-marks}, for each sign
there is at most one block $b$ with $s\pm e_b\in H$. The deleted
slot in that block is uniquely determined. There are at most
$j(4n)^{j-1}$ choices of the marked position and the remaining
entries, so the deletion costs $O_J(n^{j-1})$ tuples. Allowing
repeated slots changes the count by another $O_J(n^{j-1})$, as is
seen by fixing a coincident pair of positions.

Take a Haar-uniform character $\chi$ of the compact dual of $G/H$ and put
\[
 X=2\sum_b\frac{r_b}{n}\operatorname{Re}\chi(e_b).
\]
Then $|X|\le2$ since $\sum_b r_b\le n$. The factor
$2r_b\operatorname{Re}\chi(e_b)$ is the sum of the characters of
the two signed marks over the $r_b$ retained slots. Expanding
$(nX)^j$ and using $\mathbb E\chi(s)=\mathbf1_{s\in H}$ thus
counts exactly the ordered signed $j$-tuples with total mark in
$H$. Each distinct-slot array has $j!$ orderings. Accounting for
the errors gives $j!A_j(L)=\mathbb E(nX)^j+O_J(n^{j-1})$.
The group $H$ was chosen for the cutoff $J$, so the same $X$
works for every $1\le j\le J$.
\end{proof}

\begin{corollary}\label{thm:shell-limit}
Given any sequence of integral positive definite lattices $L_i$ of ranks
$n_i\to\infty$, there is a subsequence and a probability measure $\nu$
on $[-2,2]$ such that for every fixed integer $j\ge0$,
\[
 \lim_i A_j(L_i)/n_i^j=\frac1{j!}\int t^j\,d\nu(t).
\]
If $L_i$ have minimum at least two, then $\nu$ has mean zero.
\end{corollary}

\begin{proof}
Choose integers $J_i\to\infty$ sufficiently slowly that
$C_{J_i}/n_i\to0$, and extract a weakly convergent subsequence of the
probability laws from Theorem~\ref{thm:shell-finite}. All fixed moments
converge by compact support. The mean is the limit of $A_1(L_i)/n_i$.
\end{proof}
\begin{corollary}\label{cor:sharp-shell-constant}
For every fixed positive integer $j$ one has
\[
 \lim_{n\to\infty}\ \sup_{\operatorname{rk}(L)=n}
             \frac{A_j(L)}{n^j}=\frac{2^j}{j!},
\]
where $L$ ranges over positive definite integral lattices.
\end{corollary}

\begin{proof}
Theorem~\ref{thm:shell-finite} bounds $j!A_j(L)/n^j$ above by
$2^j+O_j(1/n)$. In $\mathbb Z^n$, the $2^j\binom nj$ vectors with
$j$ entries equal to $\pm1$ give the matching lower bound.
\end{proof}

This sharpens the fixed-$j$ leading upper constant
$2^j/(j-1)!$ in \cite[Theorem~1.1, (3)]{IntegralReverse}.
The statement concerns a fixed squared norm as dimension grows.

\section{Classification and unimodular realization of the shell limits}
\label{sec:classified-shell-laws}

Set $A_0(L)=1$. Given a measure $\mu$ on an abelian group
written additively, $\mu^{*j}(0)$ denotes the mass at the identity
of its $j$-fold convolution, with $\mu^{*0}=\delta_0$.

\begin{theorem}\label{thm:all-shell-limits}
A sequence $(a_j)_{j\geq0}$ occurs as
\[
       a_j=\lim_{m\to\infty}\frac{j!\,A_j(L_m)}{n_m^j}\qquad(j\geq0)
\]
for positive definite integral lattices $L_m$ of ranks $n_m\to\infty$
if and only if there are a countable discrete abelian group $\Gamma$
and a symmetric nonnegative measure $\mu$ on $\Gamma$, of total mass
at most one, such that
\[
                  a_j=2^j\mu^{*j}(0)\qquad(j\geq0).
\]
Every sequence in this classification is realized by odd unimodular
lattices. It is realized by even unimodular lattices if and only if
$a_{2j+1}=0$ for every $j\geq0$.
\end{theorem}

Equivalently, choose elements $g_i\in\Gamma$ distinct up to sign
and weights $\lambda_i>0$ with $\sum_i\lambda_i\le1$. The list of
marks may be empty, finite, or countably infinite. For a Haar-random character
$\chi$ of the compact dual group, set
\[
       X=2\sum_i\lambda_i\operatorname{Re}\chi(g_i).
\]
The series converges uniformly on the dual, and $a_j=\mathbb E X^j$.
Indeed, take $\mu=\sum_i(\lambda_i/2)(\delta_{g_i}+\delta_{-g_i})$
and apply character orthogonality. The quantity $2^{-j}a_j$ is the
probability of returning at step $j$ in the walk with step measure
$\mu$, with absorption at each step with probability $1-\mu(\Gamma)$.

\begin{proof}
\emph{Necessity.}
Assume first that the limits exist and take $J_m\to\infty$ so slowly
that $C_{J_m}/n_m\to0$ in Theorem~\ref{thm:shell-finite}. In its
proof the approximating variable has the displayed character form,
with a finitely generated group $\Gamma_m=G/H$, one weight $r_b/n_m$
per retained root component, and total weight at most one.
Its marks are distinct up to sign by \eqref{eq:distinct-block-marks}.
Sort the weights in descending order.
If needed, pad the list by zero weights, assigning to them fresh
independent generators after enlarging the group by a free summand.

By diagonal extraction each weight $\lambda_{m,i}$ has a limit
$\lambda_i$, and for each finitely supported integer vector $d$
the truth value of $\sum_i d_i g_{m,i}=0$ is eventually constant.
There are only countably many such vectors. Those with eventual value
true form a subgroup $N$ of $\mathbb Z^{(\mathbb N)}$. In the quotient
$\Gamma=\mathbb Z^{(\mathbb N)}/N$ the images $g_i$ of the standard
generators give exactly the limiting finite relations. In particular
the marks remain distinct up to sign and $\sum_i\lambda_i\le1$.
For any fixed number of leading terms, the moments of the corresponding
character sums converge by expansion, since only finitely many of
these relations enter each fixed moment. Character orthogonality gives
\[
 \mathbb E\bigl[\operatorname{Re}\chi(g_i)
                    \operatorname{Re}\chi(g_l)\bigr]
 =\tfrac12\bigl({\bf1}_{g_i=g_l}+{\bf1}_{g_i=-g_l}\bigr).
\]
The weights decrease and have sum at most one, so
$\lambda_{m,i}\le 1/(M+1)$ for $i>M$. The identity bounds the squared
$L^2$-norm of the tail after $M$ terms by
$4\sum_{i>M}\lambda_{m,i}^2\le4/(M+1)$, uniformly in $m$, and
likewise for the limiting weights. The bound $|X|\le2$ and the
Lipschitz bound for $x^j$ on $[-2,2]$ give convergence of every
moment of the full sums. This proves necessity.

\medskip
\noindent\emph{Finite quotients and parity.}
For the converse, keep finitely many positive
marks $g_1,\ldots,g_h$, and fix a moment cutoff $J\geq1$.
Let $A$ be a finite quotient of their generated subgroup in which
all signed words of length at most $J$ that were nonzero stay
nonzero. Such a quotient exists since finitely generated abelian
groups are residually finite and the indicated set of words is
finite. Write the images as $g_i$ as well, and denote the exponent
of $A$ by $s$ (take $s=1$ for the trivial group).

If all odd $a_j$ vanish, there is a homomorphism from the subgroup
generated by all positive-weight marks to $\mathbb Z/2$ carrying
every mark to $1$. Otherwise an integral relation of odd coefficient
sum would give a signed zero word of odd length, and the product of
its step masses would contribute positively to the corresponding
$\mu^{*j}(0)$. Conversely, the absence of such a relation makes the
homomorphism well defined. Intersecting the kernel of the finite
quotient map with the kernel of the restricted parity homomorphism
preserves the separation of the short words and makes the parity
homomorphism descend to $A$.

\medskip
\noindent\emph{Realization by unimodular lattices.}
Choose a large multiple $n$ of eight. For each $i\le h$ set
$r_i=8s^2\lfloor n\lambda_i/(8s^2)\rfloor$ and take $n$ large
enough that $r_i>Js^2$ for all these positive-weight marks.
Put $r=\sum r_i$ and map
\[
 f:\mathbb Z^r\longrightarrow A
\]
by sending each coordinate vector in block $i$, of length $r_i$,
to $g_i$. This map is onto. Its kernel $K$ has covolume $|A|$.
For $\xi\in\widehat A$ use the additive description of characters
in $\mathbb Q/\mathbb Z$. Let $y_\xi\in\mathbb Q^r$ take in each
coordinate of block $i$ the common representative in $[0,1)$ of
$\xi(g_i)$. Define
\[
                  L_0=\bigcup_{\xi\in\widehat A}(K+y_\xi).
\]
Every $y_\xi$ pairs integrally with $K$ by the definition of $f$.
The vector $y_\xi+y_\eta-y_{\xi+\eta}$ is integer and constant on
each block. It lies in $K$, since block-constant integer vectors
have image zero under $f$ when every $r_i$ is divisible by $s$.
Thus the cosets in the union form a subgroup of $K^*/K$.
Distinct characters give distinct cosets since the marks generate
$A$. Moreover $(y_\xi,y_\eta)\in8\mathbb Z$, by the divisibility
$8s^2\mid r_i$. Thus $L_0$ is integral, and the index
$[L_0:K]=|A|=\operatorname{covol}(K)$ makes it unimodular.
When the parity character exists, $K$ is even,
because $f(z)=0$ implies $\sum z_i\equiv0\pmod2$. The identity
$(y_\xi,y_\xi)\in8\mathbb Z$ then makes $L_0$ even as well.
Any nontrivial character is nonintegral on at
least one entire block. Every vector in its coset has squared norm
at least $\min_i r_i/s^2>J$, since each coordinate in a shifted
block has distance at least $1/s$ from the integers. The shells
of $L_0$ through $J$ therefore agree with those of $K$.

Take $L=L_0\perp E_8^{(n-r)/8}$. The exponent is a nonnegative
integer. If the list of marks is empty use just the indicated $E_8$
sum. For fixed $j\le J$, ordered signed choices of $j$ distinct
coordinates of $\mathbb Z^r$ with zero total mark parametrize the
leading part of $j!A_j(K)$. Allowing repeated coordinates in these
choices costs $O_j(n^{j-1})$. Arrays of norm $j$ using a coordinate
of absolute value at least two also number $O_j(n^{j-1})$.
A nonzero contribution of norm $l$ from the $E_8$ sum has at most
$\lfloor l/2\rfloor$ occupied factors and hence has
$O_j(n^{\lfloor l/2\rfloor})$ choices. Vectors using such factors
contribute $O_j(n^{j-1})$ in total. It follows that
\[
 \frac{j!A_j(L)}{n^j}
  =\mathbb E_{\widehat A}
       \left(2\sum_{i\le h}\frac{r_i}{n}
                      \operatorname{Re}\chi(g_i)\right)^j
       +O_j(n^{-1}).
\]
The finite quotient preserves these moments with weights $r_i/n$
because only relations of length at most $j$ occur.

Let $J$ tend to infinity, exhaust the positive-weight marks, and at
each stage take $n$ sufficiently large that the total rounding error
is at most $1/J$ and $n$ increases to infinity. For each fixed $j$,
the finite quotients preserve the moments of the retained terms
once $J\ge j$. The omitted weights have total mass tending to zero,
and the sums are bounded by two, so the moments tend to the desired
ones. The construction is even in the parity case, and an even
lattice has no odd shells. In every case adjoining one copy of
$\mathbb Z$ makes the lattice odd unimodular and preserves all the
limits. Terms involving a nonzero vector in this fixed summand
contribute only $O_j(n^{j-1})$, and $(n+1)^j/n^j\to1$.
\end{proof}

For the following statement write $T_L(q)=\sum_{j\ge0}A_j(L)q^j$
for the theta series in its nome.

\begin{corollary}\label{cor:normal-shell-limits}
The entire functions obtainable as locally uniform limits of
$z\mapsto T_{L_m}(z/n_m)$ for $n_m=\operatorname{rk}(L_m)\to\infty$,
on the expanding disks $|z|<n_m$, are exactly
$z\mapsto\mathbb E e^{zX}$ for the laws above.
All of them are obtainable with odd unimodular lattices. The even
unimodular limits are precisely those with zero odd moments.
\end{corollary}

\begin{proof}
Local uniform convergence gives convergence of the Taylor coefficients
by Cauchy's formula, proving necessity. For sufficiency, take the
unimodular construction above and choose $n$ still larger at each
stage. For $0<q\le1/2$, $T_{\mathbb Z}(q)\le e^{3q}$ and the Gaussian
sum on any real translate of $\mathbb Z$ is at most $T_{\mathbb Z}(q)$
by Poisson summation. If the shift has distance $\delta\ge1/s$ from
$\mathbb Z$, this sum is at most
$2\sum_{l\ge0}q^{(l+\delta)^2}\le4q^{1/s^2}$.
At $q=J/n$ choose $n$ so that this last bound is at most $1/2$.
The combined mass of all nontrivial cosets of $K$ in $L_0$
is at most $|A|e^{3J}2^{-\min_i r_i}$ when there are nontrivial
cosets, and can be made at most $1/J$.
Also $T_{E_8}(J/n)^{(n-r)/8}\le2$ for $n$ sufficiently
large since $E_8$ has minimum two. By coefficient positivity these
estimates still apply at smaller nonnegative nomes. For each fixed
$R>0$ and $J\ge R$, the mass of $K\subseteq\mathbb Z^r$ at $R/n$
is at most $e^{3R}$. These bounds give local boundedness on $|z|\le R$
for this realizing sequence. Its Taylor coefficients converge to
$\mathbb E X^j/j!$, so the normal-family theorem gives local uniform
convergence to $\mathbb E e^{zX}$. Appending one unit summand and
replacing $n$ by $n+1$ preserves this convergence.
\end{proof}

\begin{corollary}\label{cor:third-reduced}
Among integral lattices of rank $n$ without unit vectors, the largest
number of vectors of norm three is $n^3/3+O(n^2)$ as $n\to\infty$.
For any sequence attaining leading coefficient $1/3$, every limiting
shell profile is given by the walk with equal steps $+1,-1$ on
$\mathbb Z/3$. The optimal leading coefficient is attained along a
sequence of odd unimodular lattices without unit vectors.
\end{corollary}
\begin{proof}
Use Theorem~\ref{thm:shell-finite} with $J=3$ and put $Y=X/2$.
The unit-free condition gives $\mathbb E Y=O(1/n)$. On $[-1,1]$,
\[
  0\le(1-Y)(Y+1/2)^2=1/4+3Y/4-Y^3.
\]
Thus $6A_3(L)/n^3\le2+O(1/n)$. The kernel of the coordinate-sum
map $\mathbb Z^n\to\mathbb Z/3$ has no units and has precisely
$2\binom n3$ vectors of squared norm three: their three entries have
the same sign. For $n$ sufficiently large and divisible by $72$, the
unimodular extension in the proof of Theorem~\ref{thm:all-shell-limits}
for this one mark has the very same first three shells. Its norm-three
vectors make it odd.

Now use the character model of Theorem~\ref{thm:all-shell-limits}
on a subsequence where each normalized shell count converges
(such subsequences exist by the uniform bounds in
Theorem~\ref{thm:shell-finite}). In the limiting model
$\mathbb E Y=0$ and equality forces $Y\in\{1,-1/2\}$ almost surely,
with Haar mass $1/3$ at $1$. A character gives $Y=1$ precisely if the
positive weights sum to one and its value on every active mark is one.
This set is the annihilator of the subgroup generated by the marks.
Its Haar mass $1/3$ forces that subgroup to have order three.
The zero mark has mass $\mathbb E Y=0$, and symmetry gives equal mass
on the two nonzero elements. Since the marks were chosen distinct
up to sign, there is exactly one active mark up to sign, of weight
one and order three. This determines every limiting moment.
\end{proof}

\section{The cubic shell in the absence of unit vectors}

Let $K_t=\{z\in\mathbb Z^t:\sum_i z_i\equiv0\pmod3\}$. Its
norm-three vectors have three distinct nonzero coordinates, all
of the same sign. In particular $A_3(K_t)=2\binom t3$.
For structural results on configurations of vectors of squared
norm three see Neumaier \cite{NeumaierThree} and
Cao, Koolen, Liu and Yang \cite{CaoEtAl}.

\begin{theorem}\label{thm:unitfree-cubic}
For all sufficiently large $n$, an integral lattice $L$ of rank $n$
and minimum at least two satisfies
\[
                     A_3(L)\le 2\binom n3.
\]
The equality cases are $K_n$ and, when $3\mid n$, its integral
unimodular overlattice generated by $K_n$ and
$\tfrac13\mathbf1+a e_1$, where $a\equiv n/3\pmod3$.
\end{theorem}

\begin{proof}
\emph{Recovery of a large ternary sublattice.}
Suppose there is a sequence of ranks tending to infinity and lattices
with $A_3(L)\ge2\binom n3$ that do not have the stated description.
Apply the diagonal extraction in the necessity proof of
Theorem~\ref{thm:all-shell-limits}, taking the cutoffs $J\to\infty$
sufficiently slowly as there, and passing to a further subsequence
on which all fixed shell counts normalized by $n^j$ converge.
Corollary~\ref{cor:third-reduced} and its equality argument give a
single positive limiting weight equal to one, with mark of order
three. Thus the largest selected root component has rank $n-o(n)$.
Its marked generator in the
finite-stage quotient $G/H$ has order exactly three for all
sufficiently large members of this subsequence: the relations
$e_1=0$ and $3e_1=0$ have stabilized to false and true,
respectively. Here the index $1$ indicates the largest weight in
each member of the sequence. This component is therefore of type
$A_{t-1}$, since a $D$-mark has order dividing two.

In the notation of Theorem~\ref{thm:shell-finite}, the relation
$3e_1\in H$ gives an admissible completion $Pz+u\in L$, where $z$
has three entries $+1$ in this component and vanishing coordinates
elsewhere, $u$ is orthogonal to all selected spans, and
$\|u\|^2=9/t$. On this block, $P$ is orthogonal projection
onto the zero-sum hyperplane. The map
\[
 w\longmapsto Pw+\frac{\sum_i w_i}{3}u
\]
is an isometry from $\mathbb R^t$ onto the sum of that hyperplane
and $\mathbb R u$, since the square of the second term is
$(\sum_i w_i)^2/t$. Its restriction to $K_t$ has image in $L$,
because $K_t$ is generated by the zero-sum integral arrays and
$z$, whose images lie in $L$. Identify this subspace with $\mathbb R^t$
and put $h=n-t=o(n)$.

\medskip
\noindent\emph{Removal of the residual dimensions.}
For any $x\in L$ of squared norm at most three, write $x=z'+v$
according to this subspace and its orthogonal complement. The first
projection belongs to
$K_t^*=\mathbb Z^t+\mathbb Z(\mathbf1/3)$.
For large $t$, a nonintegral coset there has squared norm at least
$t/9>3$. Hence all these $z'$ are integral. The vectors $v$
arising from this finite collection of short $x$ generate an integral
lattice $B$ of rank at most $h$: their mutual inner products are
differences of integers. An integral subgroup generated by finitely
many vectors in a Euclidean space is discrete, since every nonzero
element has squared norm at least one.

For a vector of squared norm three, consider the squared norm of
$z'$. If it is three, then $v=0$ and $z'\in K_t$, since any other
integral coset modulo $K_t$ contains a unit. If it is two, then
$\|v\|^2=1$. For $z'\in K_t$ this would give a unit $v\in L$.
For $z'\notin K_t$ one may replace $z'$ by $\pm e_i$ in the same
coset. The vector $\pm e_i+v$ would be a root with nonzero projection
to $A_{t-1}$ and also with nonzero projection orthogonal to it,
contrary to the decomposition into irreducible root components.
Thus no such vector occurs. If $\|z'\|^2=1$, there are at most
$2t$ choices of $z'$ and at most $A_2(B)$ choices of $v$.
If $z'=0$, there are at most $A_3(B)$ choices. Together these
give $O(th^2+h^3)$ by Theorem~\ref{thm:shell-finite}, with zero
contribution for $h=0$.
We have shown
\[
               A_3(L)\le2\binom t3+O(th^2+h^3).
\]
If $h>0$, since $t/n\to1$ and $h/n\to0$, the error is
$o(n^2h)$, strictly smaller than
$2[\binom n3-\binom t3]\asymp n^2h$. Thus $h=0$ eventually, and
the lattice is an integral overlattice of $K_n$ without units.

\medskip
\noindent\emph{The integral overlattices.}
The covolume of $K_n$ is three, so every proper integral overlattice
has index three, as its index squared divides $\det K_n=9$.
An integral-coordinate vector outside
$K_n$ generates with it $\mathbb Z^n$, excluded by the unit
condition. Any other overlattice has a generator modulo $K_n$
of the form $y=\tfrac13\mathbf1+a e_1$ with $a$ taken modulo
three, after changing its sign if necessary. The condition
$3y\in K_n$ forces $3\mid n$, and
$\|y\|^2=n/9+2a/3+a^2$ is integral precisely when
$a\equiv n/3\pmod3$. Since $y\in K_n^*$, these conditions also suffice
for an integral index-three extension. Vectors in its two new cosets
have squared norm at least $n/9$, so for $n>27$ it is unit-free
and has the same cubic shell
as $K_n$. This contradicts the choice of sequence and proves the
theorem.
\end{proof}
\begin{corollary}\label{cor:min-three-kissing}
Let $M_3(n)$ be the largest number of norm-three vectors in a
rank-$n$ integral lattice of minimum at least three. Then
\[
                         \limsup_{n\to\infty}\frac{M_3(n)}{n^2}
                            =\frac43 .
\]
\end{corollary}

\begin{proof}
Write $S$ for the set of norm-three vectors and $N=|S|$. Distinct
nonopposite vectors of $S$ have inner product $0$ or $\pm1$: an
inner product $\pm2$ would give a root by addition or subtraction.
This line-system interpretation is classical
\cite[Proposition~1]{NeumaierThree}.
For $x\in S$ project the neighbors $y\in S$ with $(x,y)=1$
orthogonally to $x^\perp$. The projected vectors $y-x/3$ have
squared norm $8/3$ and after normalization their distinct inner
products belong to $\{-1/2,-1/8,1/4\}$. Apply
\cite[Theorem~5.4]{SphericalAngles} with one nonnegative inner
product $\alpha=1/4$ and negative gap $\beta=1/8$. This bounds
the number of neighbors by
$(1+\alpha/\beta)\,2(n-1)+o(n)=(6+o(1))n$, uniformly in $x$
and the lattice. The opposite neighbors give the same bound by
negation. Thus the Gram matrix $G$ of $S$ has
\[
       (3N)^2=(\operatorname{tr}G)^2
       \le n\operatorname{tr}(G^2)
       \le nN\bigl(18+(12+o(1))n\bigr).
\]
This proves the upper bound.

For $n=2^m-1$, index the coordinates by the nonzero elements $g_i$
of $\mathbb F_2^m$ and take the kernel of
$\mathbb Z^n\longrightarrow\mathbb F_2^m$, $e_i\mapsto g_i$.
This is the integral-coordinate preimage of the binary Hamming
code. See \cite[Section~2]{MartinetVenkovOdd} for related
code constructions of lattices of minimum three. It has no vectors of norm one
or two. Each unordered pair of distinct marks determines a
unique third mark with which their sum is zero. The $n(n-1)/6$
unordered zero-sum triples support eight norm-three vectors each,
giving $4n(n-1)/3$ and establishing the claimed limsup.
\end{proof}
\section{Exact shell maxima in large rank}\label{sec:exact-shell}

For $4\mid n$ let $D_n^+=D_n\cup((\frac12,\ldots,\frac12)+D_n)$,
where $D_n=\{z\in\mathbb Z^n:\sum z_i\in2\mathbb Z\}$.
Regev and Stephens-Davidowitz determined the exact maximum for squared
norm at most two in every rank \cite[Theorem~4.1]{IntegralReverse}.
Kominers classified equality in their general spherical-code bound for
one shell \cite{KominersShell}. The next theorem determines the largest
shell itself for every fixed squared norm in sufficiently large rank.

\begin{theorem}\label{thm:exact-shell}
For every integer $j\ge1$ there is $n_0(j)$ such that in every rank
$n\ge n_0(j)$ and every positive definite integral lattice $L$,
\[
 A_j(L)\le A_j(\mathbb Z^n).
\]
For odd $j$, equality holds precisely for $L\cong\mathbb Z^n$.
For even $j$, the equality cases up to isometry are $\mathbb Z^n$,
$D_n$, and, when $4\mid n$, $D_n^+$.
In particular, for each fixed positive integer $j$ and all sufficiently
large $n$, $\mathbb Z^n$ uniquely maximizes the number of vectors of
squared norm at most $j$ among integral lattices of rank $n$.
\end{theorem}

\begin{proof}
For $j=1$ the assertion follows by splitting unit axes. Fix $j\ge2$.

\medskip
\noindent\emph{A small reduced complement.}
There are constants $\eta_j>0$ and $N_j$ such that if
$n\ge N_j$ and $K$ has rank $1\le d\le\eta_j n$ and contains no
unit vector, then
\begin{equation}\label{eq:small-complement-shell}
 A_j(\mathbb Z^{n-d}\perp K)< A_j(\mathbb Z^n).
\end{equation}
Indeed, the shell counts of an orthogonal sum are the convolution
of the two shell-count sequences. For $d\le n/2$, the term from the
first shell of $\mathbb Z^d$ in the convolution for $\mathbb Z^n$
is $2d\,A_{j-1}(\mathbb Z^{n-d})\gg_j d n^{j-1}$, using
$j-1$ distinct coordinates with signs. This term is zero for $K$.
The contributions to the convolution from those shells of $K$ of
squared norm $2\le i\le j$ are bounded above by
\[
 \ll_j\sum_{i=2}^j d^i n^{j-i}=O_j(d^2 n^{j-2}),
\]
using $A_i(K)\ll_i d^i$ from Theorem~\ref{thm:shell-finite}.
The norm-zero terms agree, and the remaining terms for $\mathbb Z^d$
are nonnegative. Taking $\eta_j\le1/2$ small enough gives the strict
inequality.

\medskip
\noindent\emph{A large root component.}
Suppose $A_j(L)\ge A_j(\mathbb Z^n)$. Take the random variable of
Theorem~\ref{thm:shell-finite} for $J=j$. Since
$A_j(\mathbb Z^n)\ge2^j\binom nj$, we have
$\mathbb EX^j\ge2^j-O_j(n^{-1})$. On $[-2,2]$ one has
$t^j\le 2^{j-2}t^2$. Hence
$\mathbb EX^2\ge4-O_j(n^{-1})$, and the same simultaneous moment
estimate gives $A_2(L)\ge2n^2-O_j(n)$. A component of rank $t$ has
$t(t+1)$ roots in type $A$, $2t(t-1)$ in type $D$, and at most
$30t$ in the exceptional types. If $r$ denotes the largest type-$D$
rank (zero if none exists), summing over the orthogonal components gives
\[
 A_2(L)\le n\max\{n+1,2r,30\}.
\]
It follows that $L$ contains an irreducible root component $D_r$ with
$r\ge n-O_j(1)$ in all sufficiently large ranks.

Let $V$ be the span of this $D_r$ and choose its standard coordinates.
The projection of $L$ to $V$ lies in
$D_r^*=\mathbb Z^r\cup((\frac12,\ldots,\frac12)+\mathbb Z^r)$.
Let $L_1$ consist of the elements with integral projection and let
$M$ be the projection of $L_1$ onto $V^\perp$. Then $L_1$ has
index at most two in $L$ and $M$ spans $V^\perp$. Inner products
in $M$ are integral, since they are differences of inner products
in $L_1$ and in $\mathbb Z^r$. Thus $M$ is discrete and has rank
$n-r$. For $r>4j$ every vector of squared norm $j$ lies in
$L_1\subset\mathbb Z^r\perp M$, as half-integral projection costs
at least $r/4$. Removing all unit axes of $M$ leaves a reduced
summand of rank at most $n-r=O_j(1)$. Applying
\eqref{eq:small-complement-shell} to this summand shows that $M$ is
standard eventually, since a nonzero reduced summand would imply
$A_j(L)<A_j(\mathbb Z^n)$.

\medskip
\noindent\emph{Equality and the overlattices of $D_n$.}
Identify the ambient $\mathbb Z^r\perp M$ with $\mathbb Z^n$.
All vectors in the $j$th shell of $L$ lie in the $j$th shell of
$\mathbb Z^n$, and by assumption the two shells coincide. They
contain all signed sums of $j$ distinct unit coordinates. For
$n\ge j+1$, two such sums with the same $j-1$ other coordinates
have difference $e_i\pm e_k$, for any $i\ne k$. Consequently
$D_n\subset L\subset D_n^*$. If $j$ is odd, the shell contains
an integral vector of odd coordinate sum and thus $\mathbb Z^n\subset L$.
Unimodularity of $\mathbb Z^n$ now forces equality. For even $j$,
an integral overlattice of $D_n$ has index at most two by its Gram
determinant four. The integral-coordinate extension is $\mathbb Z^n$.
A half-integral extension has generator of norm congruent to $n/4$
modulo $\mathbb Z$, so it requires $4\mid n$. The two half-spin
classes are interchanged by a coordinate sign change preserving
$D_n$. This gives exactly $D_n$ and the stated index-two extensions.

Conversely, all integer vectors of even squared norm have even
coordinate sum, and half-integral vectors have squared norm at
least $n/4$. Thus $D_n$ and, when defined, $D_n^+$ have the same
even $j$th shell as $\mathbb Z^n$ when $n>4j$. For the ball count
apply the proven bounds simultaneously for $1\le i\le j$.
Equality forces equality on the first shell, hence $L\cong\mathbb Z^n$.
\end{proof}

\begin{corollary}
Fix an integer $j\ge1$. For all sufficiently large $n$, a finite subset
$S\subset S^{n-1}$ with $(u,v)\in j^{-1}\mathbb Z$ for all $u,v\in S$
has cardinality at most $A_j(\mathbb Z^n)$. Equality holds precisely
for an orthogonal image of the normalized $j$th shell of $\mathbb Z^n$.
\end{corollary}
\begin{proof}
The $\mathbb Z$-span of $\sqrt j S$ is integral. It is discrete: pairing
with any real basis chosen from $\sqrt j S$ embeds this span into
$\mathbb Z^r$ through an invertible real map on its $r$-dimensional
span. Extend the lattice to rank $n$ by orthogonally adjoining
$\sqrt{j+1}\mathbb Z^{n-r}$, which contributes no vector to the
$j$th shell. Theorem~\ref{thm:exact-shell} bounds the cardinality.
In the equality cases all the lattices listed there have the same $j$th
shell as the standard lattice, up to orthogonal equivalence.
\end{proof}

\section{Stable finiteness at strongly modular levels}

Bounded degree in a fixed theta expansion imposes a rank bound
whenever the model theta series has a nonzero first coefficient.
This follows from the moment limit of Section~\ref{sec:shell-limit}.

\begin{corollary}\label{cor:bounded-modular-degree}
Fix convergent real power series \(g(q)=1+cq+O(q^2)\) and
\(u(q)=q+O(q^2)\), with \(c\ne0\), a positive integer \(v\), and
\(D\ge0\). Positive definite integral lattices \(L\) of minimum at
least two and rank \(n=va\) admitting
\[
 T_L(q)=g(q)^a P(u(q)),\qquad \deg P\le D,
\]
have bounded rank in terms of \(g,u,v,D\).
\end{corollary}

\begin{proof}
Suppose \(n\to\infty\) and pass to the subsequence from
Corollary~\ref{thm:shell-limit}. The coefficientwise limit of
\(T_L(x/n)\) is \(\int e^{tx}\,d\nu(t)\).
Since \(a=n/v\), the coefficientwise limit of \(a\log g(x/n)\)
is \(cx/v\), so \(g(x/n)^a\) tends to \(e^{cx/v}\).
The compositional inverse of \(n u(x/n)\) tends coefficientwise
to \(x\), since its linear term is \(x\) and its higher coefficients
tend to zero. Dividing the identity for \(T_L(x/n)\) by
\(g(x/n)^a\) and composing with this inverse shows that \(P(x/n)\)
has a coefficientwise limit \(Q(x)\). The degree bound gives
\(\deg Q\le D\), and
\[
 \int e^{tx}\,d\nu(t)=e^{cx/v}Q(x).
\]
Both sides are entire by compact support of \(\nu\).
On the imaginary axis the left side has modulus at most one
and \(|e^{cx/v}|=1\), so \(Q\) is constant.
Evaluation at zero gives \(Q=1\). The derivative at zero on the
left is the mean of \(\nu\), which is zero since the lattices
have no unit vector. On the right it is \(c/v\), a contradiction.
\end{proof}

For a squarefree positive integer \(N\) put
\(\sigma_j(N)=\sum_{d\mid N}d^j\) and
\(C_N=\mathop{\perp}_{d\mid N}\sqrt d\,\mathbb Z\).
An integral lattice \(L\) is strongly \(N\)-modular if
\(L\cong\sqrt d\,(L^*\cap d^{-1}L)\) for every \(d\mid N\).
Write \(S(L)=\tfrac12\operatorname{Char}(L)\) for its shadow.
For even \(L\) this is \(L^*\), and for odd \(L\) it is
\(L_0^*\setminus L^*\), where \(L_0\) is the even sublattice.
Set \(\mu(S)=\min_{x\in S}\|x\|^2\).

\begin{theorem}\label{thm:strong-levels}
Let \(N\in\{1,2,3,5,6,7,11,14,15,23\}\) and let \(D\) be a
nonnegative integer. Suppose \(L\) is a positive definite integral
strongly \(N\)-modular lattice rationally isometric to \(C_N^a\) and
\[
 N\mu(S(L))\ge
 \begin{cases}
 a\sigma_1(N)/4-2D,& N\text{ odd},\\
 a\sigma_1(N/2)/2-D,& N\text{ even}.
 \end{cases}
\]
Then \(L\cong C_N^b\perp K\), where \(K\) belongs to a finite set of
isometry classes depending only on \(N\) and \(D\).
\end{theorem}

\begin{proof}
The theta series and the rescaled shadow theta series have the
expansions \cite[Theorem~9 and Corollary~3]{RainsSloane}
\cite[Theorem~1]{NebeStrong}
\[
 T_L(q)=g_1(q)^aP(g_2(q)),\qquad
 T_{\sqrt N S(L)}(q)=s_1(q)^aP(s_2(q)).
\]
Here \(T_X(q)=\sum_{x\in X}q^{\|x\|^2}\),
\(g_1=1+2q+O(q^2)\), and \(g_2=q+O(q^2)\).
For odd \(N\), the leading exponents of \(s_1,s_2\) are
\(\sigma_1(N)/4\) and \(-2\). For even \(N\) they are
\(\sigma_1(N/2)/2\) and \(-1\). Since the leading exponent of
\(s_1^a s_2^i\) is strictly decreasing in \(i\), the minimum
of the rescaled shadow determines \(\deg P\).
The displayed hypothesis therefore gives \(\deg P\le D\).

Nebe's splitting theorem \cite[Theorem~3(iii)]{NebeStrong}
gives \(L=C_N^b\perp K\), where \(K\) is strongly \(N\)-modular,
has no unit vector, and satisfies the same shadow-deficit bound
with \(a\) replaced by \(a-b\). Its theta expansion has degree
at most \(D\). Apply Corollary~\ref{cor:bounded-modular-degree}
with \(v=\sigma_0(N)\) to bound \(\operatorname{rk}(K)\).
Since \(K\cong\sqrt N K^*\), its Gram determinant is
\(N^{\operatorname{rk}(K)/2}\). Bounded rank therefore gives
finiteness up to isometry.
\end{proof}

For prescribed odd minimum \(\mu\ge3\), the \(s\)-extremal
shadow equalities of Nebe and Schindelar
\cite[Theorems~2.1 and~2.2]{NebeSchindelar} give the hypothesis of
Theorem~\ref{thm:strong-levels} with \(D=\mu-1\), apart from their
listed exceptional lattices. These form a finite list. For a lattice
of minimum \(\mu\ge3\) the factor \(C_N^b\) is absent. Thus the
isometry classes form a finite set, answering their fixed
odd-minimum question \cite[Introduction]{NebeSchindelar}.

\section{A linear bound for binary self-dual codes}
\label{sec:binary-linear}

For a binary self-dual code \(C\subset\mathbb F_2^n\), write
\(\operatorname{wt}\) for Hamming weight. Its shadow is
\[
 S(C)=\{x\in\mathbb F_2^n:x\cdot c=\operatorname{wt}(c)/2
                  \pmod 2\text{ for every }c\in C\}.
\]
The right side is linear on \(C\): the correction term in the
weight of a sum counts an intersection of supports, which is even
by self-orthogonality. Since \(C=C^\perp\), \(S(C)\) is a single
coset of \(C\). Write \(s(C)=\min_{x\in S(C)}\operatorname{wt}(x)\).

A weight-two word forces all codewords to have equal entries on
its two coordinates. Thus the length-two repetition code splits
off orthogonally. Its shadow has minimum weight one, so deleting
the summand reduces \(n\) by two and \(s(C)\) by one.
Iterating gives the reduced code \(C_0\), which has no words of
weight two, and preserves \(n-2s(C)\). Elkies asked whether the
reduced length is bounded for each fixed \(k\) when
\(s(C)\ge(n-8k)/2\) \cite[p.~650]{ElkiesLong}. This is
Hypothesis~2.9 of Bennett and Fridberg \cite{BennettFridbergCodes}.

\begin{theorem}\label{thm:binary-linear}
If \(C\) is a binary self-dual code of length \(n\) and
\(s(C)\ge(n-8k)/2\) for an integer \(k\ge0\), the length \(n_0\)
of its reduced code satisfies
\[
 n_0\le \frac{10163}{370}\,k .
\]
\end{theorem}

\begin{proof}
Replace \(C\) by its reduced code and write its length as \(n=2m\).
Assume \(m>0\). Take a minimum-weight shadow word \(x\), and put
\(\delta=m-\operatorname{wt}(x)\). The all-ones word is in \(C\)
because \(C\) is even and self-dual. Complementation preserves
the shadow, so \(0\le\delta\le4k\).

The projection of \(C\) onto the coordinates outside
\(\operatorname{supp}(x)\) is injective. Any nonzero codeword
supported on \(\operatorname{supp}(x)\) would decrease the
weight of \(x\) when added to it. Thus there is an information
set of size \(m\) among the zero coordinates of \(x\).
With it first, the generator matrix is \([I_m\mid A]\) and
\(x=(0,w)\) with \(\operatorname{wt}(w)=m-\delta\).
Self-duality gives \(AA^{\mathsf T}=A^{\mathsf T}A=I_m\).

Let \(a_j\) be column \(j\) of \(A\), of weight \(d_j\), and
let \(e_j\) be the \(j\)th coordinate column.
The codeword \((a_j^{\mathsf T},e_j^{\mathsf T})\) gives
\[
 w_j\equiv (d_j+1)/2\pmod 2 .
\]
Each \(d_j\) is odd by \(A^{\mathsf T}A=I_m\), and \(d_j=1\)
would give a word of weight two. In particular, \(w_j=1\)
forces \(d_j\equiv1\pmod4\) and hence \(d_j\ge5\).

Choose a random row \(b\in\mathbb F_2^m\) with independent
coordinates such that \(\mathbb E(-1)^{b_i}=\rho\), where
\(0<\rho<1\). Then \(X=(b,bA+w)\) is a shadow word.
The signed sum of its entries in the \(\{\pm1\}\) convention
has expectation
\[
 \mathbb E\bigl[n-2\operatorname{wt}(X)\bigr]
 =m\rho+\sum_{j=1}^m(-1)^{w_j}\rho^{d_j}
 \ge m\rho-(m-\delta)\rho^5 .
\]
The equality follows by multiplying expectations over the
\(d_j\) positions of \(a_j\), and the bound uses \(d_j\ge5\)
for each negative term. By minimality of \(x\), this expectation
is at most \(2\delta\). Rearrangement gives
\[
 n\le 2\delta\,\frac{2-\rho^5}{\rho-\rho^5}
 \le 8k\,\frac{2-\rho^5}{\rho-\rho^5}.
\]
Taking \(\rho=5/7\) gives the claimed constant. The case \(k=0\)
also follows, since the inequality forces \(n=0\).
\end{proof}

The order in \(k\) is optimal. Elkies's reduced code of length
\(22\) has \(s(C)=7\) \cite{ElkiesLong}. Its \(k\)-fold direct sum
is reduced, has \(n-2s(C)=8k\), and has length \(22k\).

\subsection{Quadratic comparisons and code equivalence}
For the reduced code, a uniformly distributed shadow word has
pairwise independent fair bits. Indeed, a dependence in one or
two coordinates would produce a dual word of weight one or two.
Thus the variance of its weight is \(n_0/4\). Complementation
and the bound on \(s(C)\) place all shadow weights in
\([n_0/2-4k,n_0/2+4k]\), giving \(n_0\le64k^2\).

A second quadratic bound follows from Kominers
\cite[Corollary~2]{KominersBinary}. For the Construction A lattice
\(L_C=2^{-1/2}\{z\in\mathbb Z^{n_0}:z\bmod 2\in C_0\}\),
there are no unit vectors, since such a vector would give a
weight-two codeword. Its characteristic vectors are
\(\sqrt{2}\,v\) with \(v\bmod 2\in S(C_0)\). Indeed, pairing
with \(\sqrt{2}e_i\) forces this coordinate divisibility, and
pairing with \(z/\sqrt{2}\) gives the shadow condition modulo
two. Hence \(s(L_C)=2s(C_0)\) and its theta polynomial has
degree at most \(k\). Kominers's Gaussian-mass estimate gives
\(0<P\le1\) on \([0,1/64]\), the closed range of \(u(t)\).
Applying the polynomial Markov inequality to \(P-1/2\) on this
interval gives \(2n_0=|P'(0)|\le64k^2\), hence \(n_0\le32k^2\).
The classical shadow bounds on the minimum weight of a code
are developed in \cite{RainsShadowCodes}.

In the notation of Bennett and Fridberg \cite{BennettFridbergCodes}
we have \(N_C(k)\le10163k/370\). Their Theorem~1.3 solves search
permutation code equivalence on self-dual codes of a common
reduced length \(n_0\) in time \(2^{n_0+o(n_0)}+\operatorname{poly}(n)\).
Codes of different reduced lengths are inequivalent.
Thus on codes of shadow deficit at most \(8k\), the time bound is
\(2^{O(k)}+\operatorname{poly}(n)\). In particular it is polynomial
when \(k=O(\log n)\).

\appendix
\section{The explicit rank bound}\label{app:effective}

Let \(P\) be the polynomial of Lemma~\ref{lem:poly} for a reduced
lattice of rank \(n\), and let \(d=\deg P\). Since \(P'(0)=-2n\),
the case \(d=0\) gives \(n=0\). For \(d\ge1\), write
\[
 P(z)=\prod_{i=1}^d(1-z/r_i),\qquad
 \gamma_i=\log|r_i|,\qquad F(s)=\sum_{i=1}^d(s-\gamma_i)_+ ,
\]
where \((y)_+=\max(y,0)\). The roots are nonzero because \(P(0)=1\).
We prove
\begin{equation}\label{eq:rank-actual-degree}
 n\le \frac d2\exp\!\bigl(3^{d-1}H_d\bigr),\qquad
 H_d=d\bigl(2\log(16d)+\log(65538)\bigr).
\end{equation}

\subsection{Comparison of the three evaluations}
Set \(h=\vartheta_2(2it)^2/\vartheta_3(2it)^2\) and
\(\lambda=\vartheta_2^4/\vartheta_3^4\).
Jacobi duplication gives \(\lambda(it)=4h/(1+h)^2\) and
\(\lambda(2it)=h^2\). Substituting into
\(u=\lambda(1-\lambda)/16\) and \(v=-(1-\lambda)/(16\lambda^2)\)
gives
\[
 R=-v(t)=\frac{(1-h^2)^2}{256h^2},\qquad
 -v(2t)=\frac{4096R^2}{(1-h^2)^3},\qquad
 u(2t)=\frac{(1-h^2)^3}{4096R}.
\]
The function \(h\) is continuous and tends to \(1\) as \(t\to0^+\)
and to \(0\) as \(t\to\infty\), by the theta transformation and the
cusp expansions. Hence every \(R>0\) occurs. For \(R\ge1\),
one has \(h^2\le 1/256\). It follows that
\begin{equation}\label{eq:three-args}
 0<-v(2t)\le8192R^2,\qquad 0<u(2t)\le1/R .
\end{equation}

Fix \(s\ge0\). Choose \(R\in[e^s,2e^s]\) at distance at least
\(e^s/(4d)\) from each of \(-r_1,\ldots,-r_d\).
The excluded intervals have total length at most \(e^s/2\).
For \(|r_i|\le4e^s\) the choice gives
\(|R+r_i|\ge\max(e^s,|r_i|)/(16d)\). For \(|r_i|>4e^s\)
the triangle inequality gives \(|R+r_i|\ge |r_i|/2\).
Multiplying the bounds on \(|1+R/r_i|\) yields
\[
 \log |P(-R)|\ge F(s)-d\log(16d).
\]
Choose \(t\) giving this \(R\).
By \eqref{eq:three-args}, \(|v(2t)|\le32768e^{2s}\) and
\(u(2t)\le e^{-s}\), so the factorization gives
\[
 \log |P(v(2t))|\le F(2s)+d\log(32769),\qquad
 \log |P(u(2t))|\le F(-s)+d\log 2 .
\]
The polynomial evaluations are positive by Lemma~\ref{lem:poly}.
Taking logarithms in \eqref{eq:two-cusps} therefore gives
\begin{equation}\label{eq:log-roots}
 2F(s)-F(2s)-F(-s)\le H_d\qquad(s\ge0).
\end{equation}

\subsection{Bounding the root of least absolute value}
Put \(T=\max(0,-\min_i\gamma_i)\).
For \(\gamma_i\le0\) the contribution to the left of
\eqref{eq:log-roots} is \(\min(-\gamma_i,s)\), so at least one
of these contributions is \(s\) for \(0\le s\le T\) if \(T>0\).
A positive \(\gamma_i\) contributes zero for \(\gamma_i>2s\)
and at least \(-\gamma_i\) otherwise. Thus
\begin{equation}\label{eq:root-iteration}
 s\le H_d+\sum_{0<\gamma_i\le2s}\gamma_i
 \qquad(0\le s\le T).
\end{equation}
Let \(\beta_1\le\cdots\le\beta_m\) list the positive \(\gamma_i\),
and put \(A_j=H_d+\sum_{i=1}^j\beta_i\), including \(A_0=H_d\).
If \(T>0\), then \(m\le d-1\). In this case \eqref{eq:root-iteration}
at \(s=T\) shows \(T\le A_m\). Whenever \(T>A_j\), take
\(s\) just above \(A_j\) and below \(T\). The inequality forces an
additional \(\beta_i\) to be at most \(2s\), since the first \(j\)
terms together contribute at most \(A_j-H_d\).
Letting \(s\downarrow A_j\) yields \(\beta_{j+1}\le2A_j\)
and hence \(A_{j+1}\le3A_j\). Iterating until \(T\le A_j\)
shows \(T\le3^m H_d\le3^{d-1}H_d\). The last bound also holds
if \(T=0\). Finally
\[
 2n=|P'(0)|=\left|\sum_{i=1}^d r_i^{-1}\right|\le d\,e^T .
\]
This proves \eqref{eq:rank-actual-degree}. Its right side is
nondecreasing in the positive integer \(d\), giving
\eqref{eq:rank-bound} for \(d\le k\).

\section*{Use of AI}
OpenAI's ChatGPT assisted with exploring proof strategies, developing
and checking the arguments, searching the literature, and editing
the manuscript.

\end{document}